\documentclass[11pt,a4paper,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage{booktabs,lmodern,amsmath,amssymb,mathtools}
\usepackage[expansion=false]{microtype}
\usepackage[a4paper,left=28mm,right=28mm,top=27mm,bottom=28mm,headheight=14pt]{geometry}
\usepackage[dvipsnames]{xcolor}
\usepackage{tikz}
\usetikzlibrary{arrows.meta,positioning}
\definecolor{citeblue}{RGB}{0,62,168}
\definecolor{linkred}{RGB}{168,24,36}
\definecolor{urlgreen}{RGB}{0,104,74}
\usepackage[colorlinks=true,citecolor=citeblue,linkcolor=linkred,urlcolor=urlgreen,bookmarksnumbered=true,bookmarksdepth=2,pdflang={en}]{hyperref}
\author[S. Pineda Montoya]{Santiago Pineda Montoya}
\address{Independent researcher, Colombia}
\author[V. Men{\dj}u\v{s}i\'c]{Vedran Men{\dj}u\v{s}i\'c}
\address{Independent researcher, Croatia}
\newtheorem{introtheorem}{Theorem}

\newtheorem{lemma}{Lemma}[section]

\numberwithin{equation}{section}
\newcommand{\leg}[1]{\left(\frac{#1}{p}\right)}
\newcommand{\Fp}{\mathbb F_p}
\allowdisplaybreaks[1]
\newtheorem{introcorollary}[introtheorem]{Corollary}
\title[Binomial moments at discriminant $-8$]{Two-digit transfer of binomial moments at discriminant $-8$}
\date{December 28, 2026}
\hypersetup{pdftitle={Two-digit transfer of binomial moments at discriminant -8},pdfauthor={Santiago Pineda Montoya and Vedran Mendusic}}
\begin{document}
\begin{abstract}
We compare four truncated hypergeometric periods over the modular invariant $8000$. At inert primes, two conjugate parameters determine the contributions of the pole and constant term of the first Frobenius correction. This transfers a known quartic first moment to second moments of a central binomial cube and a sextic factorial quotient modulo the square of the prime. At split primes we recover the linear sextic congruence by eliminating a common derivative. The resulting tables give proposed proofs of the remaining branches of three conjectures of Zhi-Hong Sun, with two earlier formulations obtained by reduction of precision.
\end{abstract}
\maketitle
\tableofcontents

\section{Introduction}
For a prime $p>2$ put $e=(-1)^{(p-1)/2}$. When $p\ne5$ put $\chi=\leg{-5}$. We consider four sequences
\[
 h_{2,k}=\frac{\binom{2k}k^3}{(-64)^k},\quad
 h_{3,k}=\frac{\binom{2k}k^2\binom{3k}k}{8^k},\quad
 h_{4,k}=\frac{\binom{2k}k^2\binom{4k}{2k}}{256^k},\quad
 h_{6,k}=\frac{\binom{2k}k\binom{3k}k\binom{6k}{3k}}{8000^k}.
\]
Exclude $p=5$ in signature six. Write $[f]_d=\sum_{k=0}^{p-1}f(k)h_{d,k}$, and denote the moments with weights $1,k,k^2,k^3$ by $S_d,K_d,M_d,J_d$.
For $i\ge1$ put
\[
 C_{d,i}=[(k+1)^{-i}]_d,\qquad T_{d,i}=[(2k-1)^{-i}]_d.
\]
A minus superscript omits $k=p-1$, and a superscript $H$ stops at $h=(p-1)/2$. We cancel factors before reduction. In particular $\binom{2k}k/(k+1)$ is integral, and for $k>0$ so is $\binom{2k}k/(2k-1)=2\binom{2k-2}{k-1}/k$. The higher powers used below are integral locally by the step ratio in Section~\ref{finite} and the small-prime checks. For example in the central cube the third power of each possible denominator divides the corresponding cube of the binomial coefficient.

The tables refer to Sun's Conjectures 5.15 and 5.19 in \cite{AIMS} and 2.15 in \cite{Sun21}. The earlier statements 2.15 and 2.19 in \cite{Sun20} have a different normalization. Write $m=\lfloor p/8\rfloor$, $H_m=\sum_{j=1}^m1/j$ and set, as in \cite[(5.2)]{AIMS},
\[
 R=(5-4e)\left(1+(4+2e)p-4(2^{p-1}-1)-\frac p2 H_m\right)\binom hm^2.
\]
We call $p\equiv1,3\pmod8$ split and $p\equiv5,7\pmod8$ inert, according to its behavior in $\mathbb Q(\sqrt{-2})$. For split primes write $p=x^2+2y^2$ and $X=x^2$. Indeed $\mathbb Z[\sqrt{-2}]$ is norm Euclidean by rounding both coordinates, with norm error at most $3/4$. A split prime ideal has a generator of norm $p$, unique up to sign and conjugation when the choice of prime ideal varies. Thus $X$ is well defined and is a $p$-adic unit.

\subsection{Main results}
The first statement isolates the comparison from which the inert parts of both tables follow.
\begin{introtheorem}[Transfer at an inert prime]\label{main}
For every prime $p>7$ inert in $\mathbb Q(\sqrt{-2})$, we have
\[
 eM_2\equiv K_4/2-p/8,\qquad
 \chi M_6\equiv 25K_4/98+9p/2744\pmod {p^2}.
\]
\end{introtheorem}
The proof is in Section~\ref{inert}. In the next two statements every entry is a congruence modulo $p^2$ in the inert column. The column labelled $a$ specifies the split modulus $p^a$.
\begin{introtheorem}[Central binomial cube]\label{cen}
For every odd prime $p$ one has
\[
\begin{array}{c|c|l|l}
 &a&\text{split}&\text{inert}\\\hline
 eC_{2,1}^H &3&6X-4p&-R/2-p\\
 eC_{2,2}&2&4X-(4+e)p&-3R-(2+e)p\\
 eT_{2,1}&3&p-3X&R/4-p/2\\
 eT_{2,2}&3&X+p^2/(2X)&-3R/4+p/2\\
 eT_{2,3}&3&-2X+p-p^2/X&3R/2\\
 eM_2&3&X/8-3p/16+p^2/(64X)&-R/32-p/8\\
 eJ_2&3&X/32-p/64-5p^2/(256X)&3R/128
\end{array}
\]
\end{introtheorem}
\begin{introtheorem}[Sextic reciprocal moments]\label{sex}
For every odd prime $p\ne5$ one has
\[
\begin{array}{c|c|l|l}
 &a&\text{split}&\text{inert}\\\hline
 \chi C_{6,1}&3&(14X-4p)/5-\chi p^2&5R/6+3p/5\\
 \chi C_{6,2}&2&(484X-244p)/25-\chi p&23R/3-(2/25+\chi)p\\
 \chi T_{6,1}&3&-79X/25+181p/125+26p^2/(125X)&R/20-33p/250
\end{array}
\]
\end{introtheorem}
The proofs conclude in Section~\ref{tables}. There we also prove the following consequence.
\begin{introcorollary}[Earlier normalization]\label{early}
In the respective prime ranges of Theorems~\ref{cen} and~\ref{sex}, the five central and the three sextic reciprocal evaluations, respectively, give \cite[Conjectures 2.15 and 2.19]{Sun20} modulo $p^2$, with the substitutions
\[
 C_{2,1}^H\longmapsto C_{2,1},\qquad R=(5-4e)R_2^{\mathrm{early}}(p).
\]
\end{introcorollary}

\subsection{Relation to previous results}
Sun's preprint \cite[Theorem 3.2]{SunII} already evaluates the ordinary central moments, allowing for endpoint changes and a shift for the last reciprocal power. His Theorem 3.5(ii) gives the inert half sums at $-64$ with weights $(k+1)^{-i}$ for $1\le i\le3$ modulo $p$. Our comparison supplies the next digit. In signature six, the linear split evaluation is \cite[(5.8)]{SunII}. We derive it independently and explain the sign in the following reciprocal formula in Section~\ref{tables}.

Our starting values are due to Sun \cite[Theorem 4.4]{SunK}, Sun and Ye \cite[Theorems 1.4, 1.5, 1.15]{SY}, and the van Hamme congruence proved by Mortenson \cite{Mort} and refined by Zhi-Wei Sun \cite{ZW}. Mao \cite[Theorem 1.2]{Mao} treated the unweighted central and quartic evaluations. We use Beukers' period quotients \cite{Beukers}. The cubic period at $8$ also occurs in our earlier treatment of moment comparisons \cite[Section 12]{PM}. Here it serves to determine a coefficient common to three changes of variable. We do not count the evaluations at $8$ or the earlier versions of the conjectures as separate new results.

\section{Proof strategy and dependencies}
At a split prime the period is invertible, and the level-two map has vanishing first derivative. At an inert prime the period has a double zero modulo $p$ in a suitable coordinate. A Laurent expansion retains the term which survives multiplication by that zero. We use the classical theta identities \cite{DLMF} and the Kronecker congruence \cite{KZ} to compare the local expansions. The diagram uses dashed boxes for external inputs, plain boxes for intermediate arguments and shaded boxes for the conclusions.
\begin{center}
\begin{tikzpicture}[>=Stealth,font=\small,every node/.style={draw,align=center,rounded corners=2pt,inner sep=4pt},
 ext/.style={dashed,draw=citeblue},fin/.style={thick,fill=black!6}]
\node[ext] (bk) at (0,0) {\cite{Beukers,KZ}\\quotients and lift};
\node[ext] (sun) at (-4.85,0) {Sun--Ye \cite{SY}\\split values};
\node[ext] (ki) at (4.85,0) {Sun, Mao \cite{SunK,Mao}\\quartic values};
\node (la) at (0,-1.4) {Local comparison\\Lemma~\ref{compare}};
\node (sl) at (-4.85,-2.9) {Split derivative\\Section~\ref{split}};
\node[fin] (it) at (4.85,-2.9) {Inert coefficients\\Theorem~\ref{main}};
\node[ext] (mh) at (0,-2.9) {Linear weight\\\cite{Mort,ZW}};
\node (sh) at (0,-4.35) {Finite identities\\Section~\ref{finite}};
\node[fin] (tb) at (0,-5.9) {Tables, Theorems~\ref{cen} and~\ref{sex}\\Section~\ref{tables}};
\node[fin] (re) at (0,-7.1) {Corollary~\ref{early}};
\draw[->] (bk)--(la);\draw[->] (sun)--(sl);\draw[->] (ki)--(it);
\draw[->] (la.west)-|(sl.60);\draw[->] (la.east)-|(it.120);
\draw[->] (mh)--(sl);\draw[->] (mh)--(it);
\draw[->] (sl.south)|-(tb.west);\draw[->] (it.south)|-(tb.east);
\draw[->] (sh)--(tb);\draw[->] (tb)--(re);
\end{tikzpicture}
\end{center}
All the arguments up to the final numerical examples assume $p>7$. This keeps the three inverse branches unramified in the common coordinate. The excluded primes are treated by rational arithmetic.

\section{Finite identities and endpoint terms}\label{finite}
Within a signature omit the first subscript, and use $C,D,E$ for the first three $C$-weights and $T$ for the first $T$-weight. Put $\sigma=(d-1)/d^2$ and $\lambda=-1,27/2,1,27/125$ for $d=2,3,4,6$ in order. Cancelling factorials gives
\[
 (k+1)^3 h_{k+1}=\lambda(k+1/2)(k^2+k+\sigma)h_k.
\]
By Lucas' theorem $h_p\equiv h_1=\lambda\sigma/2\pmod p$. At $k=p-1$ the multiplier on the right is $-\lambda\sigma/2$ modulo $p$. Thus $h_{p-1}\equiv-p^3\pmod{p^4}$, and
\[
 C\equiv C^- -p^2\pmod{p^3},\qquad D\equiv D^- -p\pmod{p^2}.
\]
For signature two, $C^-,D^-,E^-$ agree with the corresponding half sums modulo $p^3$ since $p\mid\binom{2k}k$ for $h<k<p$. In any signature set $A=(\lambda-1)/(\lambda\sigma)$. The following reductions are compatible with Sun's product and shift formulas \cite[Sections 2--3]{SunII}. We derive them to keep the endpoints visible.
\begin{align}
 C^-&\equiv2AM+K/\sigma+2S,\label{eqC}\\
 D^-&\equiv2AK-S/\sigma+(2+1/\sigma)C^-,\label{eqD}\\
 T&\equiv2\lambda\sigma C^-+2(\lambda-1)K-S,\label{eqT}\\
 0&\equiv (\lambda-1)J+3\lambda M/2+
   \lambda(\sigma+1/2)K+\lambda\sigma S/2.\label{eqJ}
\end{align}
Here the modulus is $p^3$. To see \eqref{eqC}, divide the recurrence by $k+1$. The resulting multiplier after removing $\lambda$ is
$k^2+k/2+\sigma-\sigma/(2(k+1))$. Sum from $0$ to $p-2$ and extend polynomial weights to $p-1$ at cost $O(p^3)$. For \eqref{eqD} divide by $(k+1)^2$ instead. The multiplier becomes $k-1/2+(\sigma+1/2)/(k+1)-\sigma/(2(k+1)^2)$. For \eqref{eqT} use
\[
 \frac{2(k+1)^2h_{k+1}}{2k+1}=\lambda(k+\sigma/(k+1))h_k,\qquad
 \frac{2k^2}{2k-1}=k+1/2+\frac1{2(2k-1)}.
\]
The second expression is zero at $k=0$, and the first sum ends at $p-2$. Summing the original recurrence gives \eqref{eqJ}.

We also need Sun's product relation \cite[Theorem 2.1]{SunII} for split primes,
\begin{equation}\label{prod}
 SC^-\equiv S^2+AK^2+p^2\pmod{p^3}.
\end{equation}
For a direct verification let $h_k=a_k\lambda^k$ with $\lambda$ now variable, and let $\theta=\lambda\,d/d\lambda$. Then $\theta S=K,\theta K=M,\theta M=J$. In
$U=(1-1/\lambda)(2SM-K^2)+SK+\sigma S^2$
the apparent pole cancels. Differentiation gives
\[
 (1+\theta)U=3SM+2(1-1/\lambda)SJ+(1+2\sigma)SK+\sigma S^2
 =2p^3 a_p\lambda^{p-1}S,
\]
since the right endpoint of the exact sum in \eqref{eqJ} is $p^3h_p$. Dividing degree $p-1+k$ by $p+k$ and using $a_p\equiv\sigma/2\pmod p$ gives $U\equiv\sigma p^2$ at our unit arguments. Only $k=0$ contributes. Now \eqref{eqC} gives $SC^--S^2-AK^2\equiv U/\sigma$.

For the central cube, the step ratio is $-(1-1/(2(k+1)))^3$. Summing it through $p-2$ yields
$S-1\equiv-S+3C^-/2-3D^-/4+E^-/8$. Hence
\begin{equation}\label{odd}
 \begin{aligned}
 E^-&\equiv -8+16S-12C^-+6D^-\pmod{p^3},\\
 T_{2,2}&=1-(2D^--E^-)/8,\qquad T_{2,3}=-1-E^-/8.
 \end{aligned}
\end{equation}
The exact equalities follow by shifting $k$ to $j+1$ for $k>0$ and cancelling the factors $2j+1$.

\section{Three local comparisons over one invariant}\label{local}
Write $B_d=-64,8,256,8000$ and $N_d=64,108,256,1728$ respectively, so that $\lambda=N_d/B_d$. Define $g_{d,k}=B_d^kh_{d,k}$ and
\[
 F_d(t)=\sum_{k\ge0}g_{d,k}t^k,\qquad P_d(t)=\sum_{0\le k<p}g_{d,k}t^k.
\]
Here $F_d$ is used as a formal power series only. In each row of the next table $u$ is an independent variable and $a$ is a multiplier.
\[
\begin{array}{c|c|c|c}
 d&s(u)&t(u)&a(u)\\\hline
 4&u/(1+256u)^3&u/(1+64u)^2&(1+256u)/(1+64u)\\
 3&u/((1+27u)(1+243u)^3)&u/(1+27u)^2&(1+243u)/(1+27u)\\
 2&u^2/(64(4-u)^3)&u/64&1-u/4
\end{array}
\]
At the cusp take $A(u)=\sqrt{a(u)}$ with constant term one. We first justify the identities
\begin{equation}\label{quot}
 F_6(s)=A F_d(t),\qquad P_6(s)A^\varphi\equiv A P_d(t)\pmod{p^3}.
\end{equation}
The superscript $\varphi$ denotes substitution $q\mapsto q^p$, where $q=\exp(2\pi i\tau)$.

\subsection{Cusp formulas}
Let $\eta_j=\eta(j\tau)$ be the Dedekind eta function at $j\tau$ and $\Delta=\eta_1^{24}$. In the first two rows $u$ is respectively $(\eta_2/\eta_1)^{24}$ and $(\eta_3/\eta_1)^{12}$. The reciprocal $1/s$ is $j(\tau)$ for the classical modular invariant $j$. For details, the Hauptmoduln of \cite[Appendix A]{Beukers} have a simple zero at infinity and a simple pole at the other cusp. At level $n=2,3$ the modular function $j$ has pole orders $1,n$, respectively, and no others. It is therefore $1/u$ plus a polynomial of degree at most $n$. Expanding
$u=q\prod_{r\ge1}((1-q^{nr})/(1-q^r))^{24/(n-1)}$
and $j=E_4^3/\Delta$ through $q^n$, where $E_4=1+240\sum_{r\ge1}r^3q^r/(1-q^r)$, gives the polynomials
\[
 768+196608u+16777216u^2,\qquad
 756+196830u+19131876u^2+387420489u^3.
\]
These are the expansions of $1/s-1/u$ in the two rows.
By \cite[Appendix C, 9.2--9.4]{Beukers}, $t$ is the respective mirror map and
\[
 F_6(s)^2=E_4,\qquad tF_4(t)^4=(\eta_1\eta_2)^8,\qquad
 tF_3(t)^3=(\eta_1\eta_3)^6.
\]
Consequently $(F_6/F_d)^{12}$ is $j^2t^3/u$ for $d=4$ and $j^2t^4/u^2$ for $d=3$. Both expressions equal $a^6$, giving the first equality of \eqref{quot}.

For $d=2$ put $u=4l(1-l)$ with $l$ the Legendre modular lambda function at $2\tau$. We use the classical theta identities with nome $\exp(\pi i\tau)$, as in \cite[Sections 20.5, 20.7, 23.15 and 23.17]{DLMF}. Jacobi's product formulas give
$l=16\eta_1^8\eta_4^{16}/\eta_2^{24}$ and
$1-l=\eta_1^{16}\eta_4^8/\eta_2^{24}$.
Thus $t=(\eta_1\eta_4/\eta_2^2)^{24}$ is the mirror map of \cite[Appendix C, 9.1]{Beukers}, and the Legendre formula
$j(2\tau)=256(1-l+l^2)^3/(l^2(1-l)^2)$ yields $1/s$.
Clausen's identity and the classical elliptic integral parametrization give
\[
 F_2(t)={}_2F_1(1/2,1/2;1;l)^2=\vartheta_3(2\tau)^4.
\]
Using $E_4(2\tau)=(1-l+l^2)\vartheta_3(2\tau)^8$ now gives the claimed multiplier. In this row the level-one quotient is composed with $q\mapsto q^2$, which commutes with $\varphi$.

For $d=2,4$ the formal quotients $F_d(t)/F_d(t^\varphi)\equiv P_d(t)\pmod{p^3}$ are \cite[Theorem 1.13, Remark 1.14 and Appendix C]{Beukers}, at levels $4,2$ prime to $p$. The cubic case is Corollary 6.2 there and the sextic case is the formal congruence in the proof of Theorem 1.26. The restriction $p>7$ meets their prime conditions. Taking the ratio in the first equality of \eqref{quot} proves the second one.

\subsection{Passing from the cusp to a Laurent series}
Use the local coordinate $v=8000s-1$ and the centers
\[
 u_4=1/64,\qquad u_3=(-23+10w)/729,\quad w^2=-2,\qquad u_2=-1.
\]
The cubic center is needed only at inert primes. In each case $t(u_d)=1/B_d$ and $s(u_d)=1/8000$. Work over the ring $\mathcal O$ of integers of the unramified quadratic extension of $\mathbb Q_p$. The necessary square roots of units exist in this ring, since the cubic multiplier at the center is $-5(1-w)^2$.
For $d=4,2$ the logarithmic derivatives $u s'/s$ are $-7/5,7/5$. For $d=3$ the norms of $u_3,1+27u_3,1+243u_3$ are $1/729,8/27,200/3$. Furthermore
$(ut'/t)^2=-25/2$ and $(ut'/t)/(us'/s)=25(1+w)/42$, both units. Thus $s$ has a unique inverse branch $u(v)$ through each indicated point. Let $A_+(v)$ be either square root of $a(u(v))$ and $A_-(v)$ its coefficientwise Frobenius conjugate over $\mathbb Z_p$. Set
\[
 P(v)=P_6((1+v)/8000),\qquad Q(v)=P_d(t(u(v))).
\]

\begin{lemma}[Common substitution]\label{compare}
In $(\mathcal O/p^3)((v))$ there is a single Laurent series $V$ defined over $\mathbb Z/p^3$ such that in all three rows
\[
 P(v)A_-(V)=A_+(v)Q(v),\qquad V\equiv v^p\pmod p.
\]
The first correction $(V-v^p)/p\bmod p$ is of the form $d_{-1}/v+d_0+O(v)$ with $d_{-1},d_0\in\Fp$.
\end{lemma}
\begin{proof}
Work first in the rational function field, with fractions whose denominators have nonzero reduction modulo $p$. The classical congruence for the modular polynomial \cite[(36)]{KZ} reads
\[
 \Phi_p(X,Y)=(X^p-Y)(X-Y^p)+pW(X,Y),\qquad W\in\mathbb Z[X,Y].
\]
At $X=8000/(1+v)$ the branch $Y\equiv X^p\pmod p$ lifts uniquely through $p^3$. Indeed the derivative in $Y$ reduces to $X^{p^2}-X$, a nonzero rational function. At each of two steps, subtract the polynomial value divided by this derivative at the current lift, retaining one more digit. At the cusp this is precisely $j(q^p)$ in the first two rows and $j(q^{2p})$ in the third. Hence $V=8000/Y-1$ is common to all three as a rational function of $v$. Its first correction has at most a simple pole at zero. In fact
\[
 (Y-X^p)/p\equiv W(X,X^p)/(X-X^{p^2})\pmod p
\]
has this property, since $X'(0)$ is a unit. The additional term $(8000/X^p-1-v^p)/p$ is regular there.

In each chart solve $8000s(u^\varphi)-1=V$ with residue $u^p$, and then $(A^\varphi)^2=a(u^\varphi)$ with residue $A^p$. The derivatives $8000s'(u^p)$ and $2A^p$ are nonzero generically, so these lifts are unique in the rational extension $A^2=a(u)$ modulo $p^3$. Its residue field embeds in the Laurent series at the cusp. Indeed $u$ is nonconstant with nonzero linear term and $a$ has a simple zero, so the quadratic extension remains a field. Thus \eqref{quot} holds in the generic extension, by reducing and dividing out $p$ twice.

Substitute the chosen inverse at $v=0$. A denominator with nonzero Laurent reduction is invertible by lifting its inverse through the nilpotent ideal $(p)$. The series $A_-(V)$ is defined by expanding at $v^p$ through the quadratic term in $V-v^p$, whose cube vanishes. Its square and residue give exactly the two defining lifts, with the inverse branch conjugated in the same way. This proves the identity without evaluating a pole at the center.
\end{proof}

\subsection{Derivatives in the three charts}
Write $B=A_+(0)/A_-(0)$, $b_\pm=A_\pm'(0)/A_\pm(0)$ and let $r,u_*$ be the first and second logarithmic derivatives of $t(u(v))$ in $v$ at zero. The entries follow by applying $\partial=(s/s')d/du$ to the rational functions above,
\[
 r=\partial t/t,\qquad u_*=\partial(\partial t/t)-r,\qquad b_+=\partial a/(2a)
 \quad\text{at }u=u_d.
\]
Put $\beta=(1-w)/(1+w)$. Then
\[
\begin{array}{c|ccc}
 d&r&u_*&b_+\\\hline
 4&0&-25/98&-3/28\\
 2&5/7&-185/343&1/14\\
 3&25(1+w)/42&-550/1029-575w/2058&1/14+5w/28
\end{array}
\]
For example, for $d=2$ we have $\partial t/t=(4-u)/(8+u)$, and in the quartic chart $ut'/t=(1-64u)/(1+64u)$ has derivative $-1/2$ with respect to $\log u$ at $u_4$. Here and below the cubic row is used at inert primes only, with $w$ conjugated to $-w$. At $u_4,u_2$ the square-root arguments are $5/2,5/4$, so $B=\leg{10},\leg5$ respectively. These are $\chi, e\chi$ at split primes and $-\chi,e\chi$ at inert primes. At $u_3$ use $A_+(0)=\sqrt{-5}(1-w)$, giving $B=\chi\beta$.
If a subscript in square brackets denotes a power-series coefficient, the chain rule gives
\[
 P_{[1]}=K_6,\quad 2P_{[2]}=M_6-K_6,\qquad
 Q_{[1]}=rK_d,\quad 2Q_{[2]}=r^2 M_d+u_*K_d.
\]

\section{The common derivative at split primes}\label{split}
Let $p>7$ be split and set $L=4X-2p-p^2/(4X)$. The upper half of the central cube has all coefficients divisible by $p^3$. Thus the three unweighted formulas in \cite[Theorems 1.4, 1.5 and 1.15]{SY} give
\[
 eS_2\equiv S_4\equiv\chi S_6\equiv L\pmod{p^3}.
\]
These are units. Consequently $P$ has a power-series inverse and $A_-(V)=A_+Q/P$ in the quartic chart is regular. Its constant term is $A_-(0)$ modulo $p^3$, by $B=\chi$. Since $b_-=-3/28$ is a unit, $A_-(z)-A_-(0)$ has a power-series inverse under composition at zero. Substituting $A_-(V)-A_-(0)$ in this inverse shows that $V$ is regular with $V(0)=0$ modulo $p^3$. To justify the composition before regularity has been proved, reduce modulo $p$ first. Both inner series then have zero constant term and positive order. For a lift, the difference from such a series is a multiple of $p$, and the Taylor expansion in that difference stops after the quadratic term. Associativity follows from the polynomial identities for finite truncations, degree by degree.

Write $l=1-V'(0)$ at this precision. Differentiating the comparison in Lemma~\ref{compare} in the quartic and central charts gives
\[
 \chi K_6\equiv-3lL/28,\qquad
 \chi K_6\equiv lL/14+5eK_2/7.
\]
By the van Hamme--Mortenson congruence \cite{Mort,ZW} we have
$4eK_2+eS_2\equiv p\pmod{p^3}$ for every $p>7$. Subtraction therefore gives
\begin{equation}\label{linear}
 \chi K_6\equiv3eK_2/7\equiv3(p-L)/28\pmod{p^3}.
\end{equation}
In particular the proof of this earlier linear evaluation uses only unweighted split values and a linear weight at $-64$.

\section{The pole and constant term at inert primes}\label{inert}
We prove Theorem~\ref{main}. Assume $p>7$ is inert. In the quartic chart $Q_{[0]}=S_4\equiv0\pmod{p^2}$ by Mao \cite[Theorem 1.2]{Mao}, and $Q_{[1]}=0$ by ramification. Reducing Lemma~\ref{compare} modulo $p$ shows that $P$ has order at least two. The same then holds for all three $Q$ modulo $p$.

Write $D_0=(V-v^p)/p\bmod p=d_{-1}/v+d_0+O(v)$ and $Y=A_+(v)Q(v)/A_-(0)$. Up to degree two, modulo $p^2$, Lemma~\ref{compare} gives
\begin{equation}\label{low}
 P\equiv Y-p b_-D_0Y.
\end{equation}
Indeed $A_-(V)\equiv A_-(v^p)+pD_0 A_-'(v^p)$, and all terms discarded after inversion have degree at least $p-1$. The correction contributes no constant term because $Y$ has order at least two modulo $p$. The quartic row first gives $P_{[0]}\equiv0\pmod{p^2}$ and then every $Q_{[0]}\equiv0\pmod{p^2}$. The first coefficients give $K_6,K_2,K_3\equiv0\pmod p$ since $r$ is a unit for the two unramified $t$-coordinates.

Let $L_2=P_{[2]}\bmod p$ and $G=-169/196$. Then
$Y_{[2]}\equiv L_2$ and $Y_{[3]}\equiv P_{[3]}\equiv G L_2\pmod p$.
Indeed the congruence $P\equiv Y\pmod p$ holds in degrees below $p$. For the other equality put $\theta=(1+v)d/dv$ and $z=27/125$. The coefficient recurrence yields
\[
 \theta^3P\equiv z(1+v)(\theta+1/2)(\theta^2+\theta+5/36)P\pmod p,
\]
since the omitted endpoint is divisible by $p^3$. Evaluating at zero leaves
$6(1-z)P_{[3]}+(6(1-z)-3z)P_{[2]}\equiv0\pmod p$,
giving $G=-1+z/(2(1-z))$.

Put $Z_1=-\chi d_{-1}L_2$ and $Z_0=-\chi d_0L_2$ in $\Fp$. Use the quantities
$k_6=\chi K_6/p\bmod p$, $k=eK_2/p\bmod p$ and $k_3=K_3/p\bmod p$. Write $b_4=-3/28$ and $b_2=1/14$. Extracting degrees one and two in \eqref{low} now gives
\begin{align}
 X_d&:=\chi(P_{[1]}-BQ_{[1]})/p\equiv b_- Z_1,\label{first}\\
 \chi(P_{[2]}-BQ_{[2]})/p
 &\equiv\chi B b_+Q_{[1]}/p+G X_d+b_- Z_0\pmod p.\label{second}
\end{align}
The divisions by $p$ in degree two are legitimate because $P_{[2]}\equiv BQ_{[2]}\pmod p$. The terms containing $Q_{[0]}$ disappear at this precision.

\subsection{Determination of both coefficients}
The linear congruence of \cite{Mort,ZW} gives $k=1/4$. Thus \eqref{first} in the quartic and central charts reads
\[
 k_6=b_4Z_1,\qquad k_6-5/28=b_2 Z_1.
\]
Subtracting gives $Z_1=-1$, $k_6=3/28$.
In signature three, \eqref{first} gives $k_6-\beta r k_3=-b_-$.
As $\beta r=25(1-w)/42$ and $k_6+b_-=5(1-w)/28$, it follows that $k_3=3/10$.
Moreover $\beta r^2=625/588$ exactly, so
\[
 \Omega=\frac{\chi M_6-(625/588)M_3}{p}\bmod p
\]
is defined and belongs to $\Fp$. Here we use that $M_3$ is a sum at the rational parameter $1/8$, although $u_3$ is quadratic. Equation~\eqref{second} gives
\[
 \begin{aligned}
 Z_0&=\frac{(\Omega-k_6-\beta u_* k_3)/2-\beta b_+ r k_3-G(k_6-\beta r k_3)}{b_-}\\
 &=\frac{14\Omega}{27}-\frac{457}{882}
   +\frac{5(343\Omega-93)}{1323}w.
 \end{aligned}
\]
To expand, use $1/b_-=(392/27)b_+$ and $\beta=(-1-2w)/3$, replacing $w^2$ by $-2$. The norm $27/392$ of $b_-$ is a unit. As $w\notin\Fp$ and both $Z_0$ and $\Omega$ belong to $\Fp$, the coefficient of $w$ vanishes. This yields $\Omega=93/343$ and $Z_0=-37/98$.

\subsection{Returning to the rational charts}
In signature four, $2Q_{[2]}=-25K_4/98$ and $\chi B=-1$. Thus \eqref{second} gives
\[
 \chi M_6\equiv\frac{25}{98}K_4
 +\{(1+2G)k_6+2b_4Z_0\}p
 =\frac{25}{98}K_4+\frac{9p}{2744}\pmod{p^2}.
\]
In signature two, $\chi B=e$, so with $r=5/7$ and $u_*=-185/343$ we obtain
\[
 \frac{\chi M_6-er^2M_2}{p}
 \equiv k_6+u_* k+2b_2rk+2G(k_6-rk)+2b_2Z_0
 =\frac{23}{343}\pmod p.
\]
Substituting the previous formula and multiplying by $49/25$ gives
$eM_2\equiv K_4/2-p/8\pmod{p^2}$, completing Theorem~\ref{main}.

\section{Evaluation of the tables}\label{tables}
We derive the results for both prime classes with the same finite recurrences. In each row a sign multiplying a moment multiplies the entire sum, including a possible endpoint.

\subsection{Central binomial cubes}
We use signed quantities throughout this calculation. Set
\[
 (s,k,c,d_2,t,m_2,j_3)=e(S_2,K_2,C_{2,1}^-,C_{2,2}^-,T_{2,1},M_2,J_2).
\]
Equations~\eqref{eqC}--\eqref{eqJ} and \eqref{odd} with $A=8$, $\sigma=1/4$ yield
\begin{align*}
 16m_2&\equiv c-4k-2s,&
 16j_3&\equiv-12m_2-6k-s,\\
 d_2&\equiv16k-4s+6c,&t&\equiv-c/2-4k-s,\\
 eT_{2,2}&\equiv 2s-3c/2+d_2/2,&
 eT_{2,3}&\equiv-2s+3c/2-3d_2/4
 \pmod{p^3}.
\end{align*}
At inert primes $s\equiv0$, $k\equiv p/4$ modulo $p^2$. By \cite[Theorem 4.4]{SunK}, $K_4\equiv-R/16\pmod{p^2}$ for both inert classes, so Theorem~\ref{main} gives $m_2\equiv-R/32-p/8$. The first two lines now give
\[
 c\equiv-R/2-p,\quad d_2\equiv-3R-2p,\quad t\equiv R/4-p/2,
 \quad j_3\equiv 3R/128\pmod{p^2}.
\]
The last line gives $-3R/4+p/2$ and $3R/2$ modulo $p^2$.

For split primes $s\equiv L$, $k\equiv(p-L)/4$ modulo $p^3$. Dividing \eqref{prod} by $L$ gives
\[
 c\equiv L+\frac{(p-L)^2/2+p^2}{L}
 =\frac32(L+p^2/L)-p\equiv6X-4p\pmod{p^3}.
\]
Then $16m_2\equiv c-p-L=2X-3p+p^2/(4X)$ and
$16j_3\equiv-12m_2-3p/2+L/2=X/2-p/4-5p^2/(16X)$.
Moreover $d_2\equiv4p-8L+6c=4X-4p+2p^2/X$, $t\equiv-c/2-p=p-3X$. Substituting these expressions in the last line gives $X+p^2/(2X)$ and $-2X+p-p^2/X$.
Finally $eC_{2,2}\equiv d_2-ep\pmod{p^2}$ in both classes, while $eC_{2,1}^H\equiv c\pmod{p^3}$. This gives Theorem~\ref{cen} for $p>7$.

\subsection{The sextic period}
Here write $(s,k,c,d_2,t)=\chi(S_6,K_6,C_{6,1}^-,C_{6,2}^-,T_{6,1})$. Since $A=-392/15$ and $\sigma=5/36$, the finite relations read
\begin{align*}
 c&\equiv-784\chi M_6/15+36k/5+2s,\\
 d_2&\equiv-784k/15-36s/5+46c/5,\\
 t&\equiv3c/50-196k/125-s\pmod{p^3}.
\end{align*}
At inert primes $s\equiv0$ and $k\equiv3p/28$ modulo $p^2$. Substitution of Theorem~\ref{main} yields
\[
 c\equiv-40K_4/3+3p/5\equiv5R/6+3p/5\pmod{p^2}.
\]
It follows that $d_2\equiv-28p/5+46c/5=23R/3-2p/25$ and
$t\equiv3c/50-21p/125=R/20-33p/250$ modulo $p^2$.

For split primes \eqref{linear} gives $k\equiv3(p-L)/28$ and $s\equiv L$ modulo $p^3$. Since $1+A(3/28)^2=7/10$, equation~\eqref{prod} gives
\[
 c\equiv\frac7{10}(L+p^2/L)+\frac35 p
 \equiv\frac{14X-4p}{5}=-\frac{28}5y^2+2p\pmod{p^3}.
\]
Thus $d_2\equiv-28p/5-8L/5+46c/5\equiv(484X-244p)/25\pmod{p^2}$ and
$t\equiv3c/50-21p/125-104L/125\equiv-79X/25+181p/125+26p^2/(125X)\pmod{p^3}$.
The two endpoint corrections $-\chi p^2$ and $-\chi p$ give Theorem~\ref{sex} for $p>7$.

The minus sign in $-28y^2/5$ agrees with \cite[Conjecture 5.19]{AIMS}. The second display of \cite[Theorem 5.8]{SunII} in version 2 has a plus sign for the cutoff at $p-2$. At $p=11=3^2+2\cdot1^2$ one obtains $815$ modulo $1331$ by summing through $9$, whereas $28/5+22\equiv560$. The full sum is $936$ since $\chi=-1$. This discrepancy is separate from the linear formula (5.8) recovered in \eqref{linear}.

\subsection{Small primes and the earlier editions}
For reproducibility, the entries below are the signed residues in table order, with the moduli of the two theorems.
\[
\begin{array}{c|c|c}
 p&\text{Theorem~\ref{cen}}&\text{Theorem~\ref{sex}}\\\hline
 3&(21,4,0,19,19,17,17)&(13,4,5)\\
 5&(22,22,9,18,19,12,21)&\text{excluded}\\
 7&(6,22,39,23,10,3,17)&(25,27,26)
\end{array}
\]
For example at $3$ the central coefficients are $1,-1/8,27/512$ and $e=-1$. Thus $eC_{2,1}^H=-15/16\equiv21\pmod{27}$. For the other entries one may start at $1$, multiply successively by $\lambda(k+1/2)(k^2+k+\sigma)/(k+1)^3$ in $\mathbb Q$, and sum with the indicated weights. The inputs on the right are $X=1$ for $3$ and $R\equiv21,23$ modulo $25,49$ respectively for $5,7$. This completes Theorems~\ref{cen} and~\ref{sex}.

The definition of $R_2$ in \cite{Sun20} omits the factor $5-4e$, equal to $1$ and $9$ in the two inert classes. Reduction modulo $p^2$ permits the full cutoff for $C_{2,1}$ as the missing term at $p-1$ has order two. Thus the inert central second weight is $-3R_2^{\mathrm{early}}-3p$ or $-27R_2^{\mathrm{early}}-p$. In the sextic column the coefficients of $R_2^{\mathrm{early}}$ in the first two rows are $(5/6,23/3)$ or $(15/2,69)$, respectively. In the other rows use the same factor and drop terms divisible by $p^2$. This proves Corollary~\ref{early}.

\section{Code and reproducibility}

The archive is available at Zenodo.
Reproducibility record: \href{https://doi.org/10.5281/zenodo.25738796}{10.5281/zenodo.25738796}.
The principal scripts in directory \texttt{04\_cm8} are \texttt{check\_cm8.py} and \texttt{chart\_cm8.py}.
The archive also includes the recorded outputs and SHA-256 manifest.
For the common GPU residue comparison, see \texttt{gpu/vector.cu},
\texttt{gpu/run.py} and \texttt{gpu/verify.py}. The latter independently
reproduces the CUDA result using exact binomial arithmetic. The recorded
table contains 3,088 rows over 193 primes, with 23,539 unpadded residues.
This computation provides finite consistency checks.

The script \texttt{chart\_cm8.py} uses SymPy to check the derivatives and field arithmetic in Sections~\ref{local} and~\ref{inert}. The independent Python script \texttt{check\_cm8.py} evaluates integer binomial coefficients, cancels powers of $p$ in the weights before inversion, and compares residues for every odd prime through $601$. It checks $545+324$ journal entries, $218$ polynomial moments, $545+324$ reductions to the earlier version and $634$ auxiliary identities. These finite tests are checks on transcription and precision. The proofs use no extrapolation from the tested range. Extending the transfer to a third digit at inert primes would require control of the next Laurent correction.
\section{Provenance statement}
This manuscript was developed with substantial assistance from OpenAI's ChatGPT and Codex in mathematical derivations, reference work, drafting and computation. Independent human verification of this version, especially the Laurent-series comparison, is pending. No formal proof verification is claimed.

\end{document}